\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb}
\usepackage{url}

\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\cl}{\operatorname{cl}}
\newcommand{\Min}{\operatorname{Min}}
\newcommand{\Max}{\operatorname{Max}}
\newcommand{\cdim}{\operatorname{cdim}}

\begin{document}

\title[Maximal sublattices of convex geometries]{Maximal sublattices of convex geometries with unbounded complement minima}
\author{Y. T. Miah}
\date{25 October 2026}

\begin{abstract}
For every integer $r\geq 3$, we construct a finite atomistic convex geometry of convex dimension exactly three having a maximal proper sublattice whose complement has exactly $r$ minimal elements and exactly two maximal elements. The lattice has $(r+2)^2$ elements and the sublattice has $(r+1)(r+2)/2+3$ elements. At $r=3$ the construction is the $25$-element example of Bhattacharjee. Thus the number of minimal elements in such a complement is unbounded even when the convex dimension is fixed at three, in contrast to the common-minimum theorem in convex dimension two.
\end{abstract}

\maketitle

\section{Introduction}

The complement of a maximal proper sublattice of a finite distributive lattice is an interval \cite{Rival1973,ChenKohTan1973}; the same conclusion holds for bounded lattices in the technical lattice-theoretic sense \cite{Adams1997}. For finite convex geometries, a different picture emerges. Adaricheva, Mata, Silberger and Zamojska-Dzienio \cite[Theorem~6.1]{Adaricheva2026} showed that in convex dimension two the complement is either an interval or the union of two intervals with a common minimum. They also gave examples with arbitrarily many \emph{maximal} complement elements as the convex dimension increases.

Bhattacharjee \cite[Theorem~B]{Bhattacharjee2026} subsequently constructed a convex geometry of convex dimension three on six points, with $25$ closed sets, admitting a maximal sublattice whose complement has three minimal elements. We extend his three-order construction to every integer $r\geq3$, obtaining $r$ minimal complement elements but only two maximal ones. The contrast shows that these two extremal counts can behave quite differently at fixed convex dimension.

A \emph{convex geometry} on a finite ground set $E$ is a closure operator $\cl$ with $\cl(\varnothing)=\varnothing$ satisfying the anti-exchange property: for every closed $A\subseteq E$ and distinct $x,y\notin A$,
\[
 x\in\cl(A\cup\{y\})\quad\Longrightarrow\quad
 y\notin\cl(A\cup\{x\}).
\]
Its lattice $L$ of closed sets is ordered by inclusion, with
$A\wedge B=A\cap B$ and $A\vee B=\cl(A\cup B)$.
A sublattice is \emph{maximal proper} if it is proper and adjoining any element outside it generates the whole lattice under meets and joins. The \emph{convex dimension} $\cdim(L)$ is the least number of linear orders of $E$ whose initial segments generate the closed sets by intersections \cite{EdelmanJamison1985,EdelmanSaks1988}. We write $\Min(C)$ and $\Max(C)$ for the minimal and maximal elements of a subposet $C$.

\section{The family and its main properties}

Fix $r\geq3$, put $m=r-2$, and set
\[
 E_r=\{a,u,v,d,f,y_1,\ldots,y_m\},\qquad
 Y=\{y_1,\ldots,y_m\}.
\]
Consider the following three linear orders on $E_r$:
\begin{align}
 a&<u<v<d<y_1<\cdots<y_m<f,\label{eq:first}\\
 f&<v<y_1<\cdots<y_m<u<d<a,\label{eq:second}\\
 d&<y_m<\cdots<y_1<u<v<a<f.\label{eq:third}
\end{align}
Let $L_r$ consist of all intersections of initial segments of these orders, including empty and full initial segments, and define
\begin{equation}\label{eq:M}
 M_r=\{\varnothing,\{a\},\{f\}\}
       \cup\{X\in L_r:d\in X\},\qquad C_r=L_r\setminus M_r.
\end{equation}

\begin{theorem}\label{thm:main}
For every integer $r\geq3$, the following hold.
\begin{enumerate}
\item $L_r$ is the lattice of an atomistic convex geometry of convex dimension exactly three.
\item $M_r$ is a maximal proper sublattice of $L_r$.
\item The minimal and maximal elements of its complement are
\begin{align*}
 \Min(C_r)&=\bigl\{\{u\},\{v\},\{y_1\},\ldots,\{y_m\}\bigr\},\\
 \Max(C_r)&=\bigl\{\{a,u,v\},\ \{f,u,v\}\cup Y\bigr\}.
\end{align*}
In particular, $|\Min(C_r)|=r$ and $|\Max(C_r)|=2$.
\item Their cardinalities are
\begin{equation}\label{eq:counts}
 |L_r|=(r+2)^2,\qquad
 |M_r|=\frac{(r+1)(r+2)}2+3,\qquad
 |C_r|=\frac{r(r+5)}2.
\end{equation}
\end{enumerate}
\end{theorem}

For $r=3$ we have $m=1$. Substituting $u=b$, $v=c$ and $y_1=e$ in \eqref{eq:first}--\eqref{eq:third} gives the three orders of \cite[Section~4, Theorem~B]{Bhattacharjee2026} exactly; the resulting $L_3$ and $M_3$ are the same $25$-element geometry and its specified maximal sublattice.

\section{Proof of the theorem}

\subsection{Closure and convex dimension}
For $S\ne\varnothing$ let $P_i(S)$ denote the smallest initial segment of the $i$th order containing $S$. Then the closure associated with $L_r$ is
\begin{equation}\label{eq:cl}
 \cl(S)=P_1(S)\cap P_2(S)\cap P_3(S),\qquad
 \cl(\varnothing)=\varnothing.
\end{equation}
Indeed, each $P_i(S)$ is closed, while every closed set containing $S$ contains the displayed intersection. In particular, $\cl$ is a closure operator with $\cl(\varnothing)=\varnothing$.

If $A$ is closed and $x\notin A$, there is an order in which $x$ follows every element of $A$; otherwise $x$ would belong to the intersection in \eqref{eq:cl}. If also $y\notin A$ and $x\in\cl(A\cup\{y\})$, then in that order $y$ must follow $x$. Consequently $y\notin\cl(A\cup\{x\})$. This proves anti-exchange.

Every pair of distinct ground-set points occurs in both relative orders among \eqref{eq:first}--\eqref{eq:third}. For the $y_i$ this follows by reversing their order; $a$ and $f$ occur at opposite ends of two orders; and the relative positions of $u,v,d$ and the $y_i$ also reverse between the displayed orders. Hence $\cl(\{x\})=\{x\}$ for every $x\in E_r$. Every closed set is the join of its singleton subsets, so $L_r$ is atomistic.

The given orders show $\cdim(L_r)\leq3$. To prove equality, consider
\begin{equation}\label{eq:PQR}
 P=\{a,u,v\},\qquad Q=\{f,v\}\cup Y,\qquad
 R=\{d\}\cup Y.
\end{equation}
These are pairwise incomparable closed sets. The respective unique upper covers in $L_r$ are
\[
 P\cup\{d\},\qquad Q\cup\{u\},\qquad R\cup\{u\}.
\]
Each displayed extension is closed, as is seen from \eqref{eq:cl}. The points outside $P$ are $\{d,f\}\cup Y$, and adjoining any of them to $P$ forces $d$. Likewise, the points outside $Q$ are $\{u,d,a\}$, each of which forces $u$ when adjoined to $Q$; the points outside $R$ are $\{u,v,a,f\}$, and each forces $u$ when adjoined to $R$. Thus any strictly larger closed set contains the indicated extension, which is consequently the unique upper cover. The three sets in \eqref{eq:PQR} are therefore meet-irreducible.

In any representation of a finite closed-set lattice by intersections of initial segments, a meet-irreducible closed set must itself be an initial segment of one of the representing orders: it equals the intersection of the least such segments containing it, and cannot be the meet of strictly larger closed sets. Initial segments of a single order form a chain. Since $P,Q,R$ are incomparable, at least three orders are needed. Therefore
\[
 \cdim(L_r)=3.
\]

\subsection{Maximality of the sublattice}
The family of closed sets containing $d$ is closed under meets and joins. Meets with either $\{a\}$ or $\{f\}$ remain in $\{\varnothing,\{a\},\{f\}\}$, and joins with such a singleton still contain $d$. Finally,
\begin{equation}\label{eq:af}
 \{a\}\vee\{f\}=E_r.
\end{equation}
Thus $M_r$ is a sublattice, and it is proper since $\{u\}\notin M_r$.

The following closed sets belong to $M_r$ for $1\leq j\leq m$:
\[
 \{d,u\},\quad \{d,u,v\},\quad \{d,y_j\}.
\]
If $X\in C_r$, then $d\notin X$, and $X$ is neither empty nor either exceptional singleton $\{a\},\{f\}$. Nor can $X$ consist of $\{a,f\}$, because \eqref{eq:af} forces $d$ into every closed set containing both points. Thus $X$ contains at least one of $u,v,y_1,\ldots,y_m$. Meeting $X$ with $\{d,u\}$ if $u\in X$, with $\{d,u,v\}$ if $u\notin X$ and $v\in X$, or with $\{d,y_j\}$ for some $y_j\in X$ otherwise, produces one of the singletons $\{u\}$, $\{v\}$, $\{y_j\}$.

The remaining missing singletons can all be obtained from any one of these. Directly from \eqref{eq:cl},
\begin{align*}
 (\{v\}\vee\{a\})\wedge\{d,u\}&=\{u\},\\
 (\{y_j\}\vee\{f\})\wedge\{d,u,v\}&=\{v\},\\
 (\{u\}\vee\{f\})\wedge\{d,y_j\}&=\{y_j\}
 \qquad(1\leq j\leq m).
\end{align*}
Since $m\geq1$, these identities propagate from any missing singleton to all of them. The sublattice already contains $\{a\}$, $\{d\}$ and $\{f\}$, so adjoining any $X\in C_r$ generates every singleton and hence every closed set. This proves maximality. It also proves that the minimal members of $C_r$ are exactly the $r$ stated singletons.

\subsection{The two maximal members of the complement}
Every member of $C_r$ avoids $d$ and cannot contain both $a$ and $f$. If it contains $a$, the first order and the exclusion of $d$ force it to lie in $\{a,u,v\}$. Otherwise it lies in
\[
 E_r\setminus\{a,d\}=\{f,u,v\}\cup Y.
\]
Both of these bounding sets are closed by \eqref{eq:cl}, belong to $C_r$ and are incomparable. They are consequently precisely the two maximal elements of $C_r$.

\subsection{Enumeration of the closed sets}
Write $Y_0=\varnothing$, $Y_j=\{y_1,\ldots,y_j\}$ for $1\leq j\leq m$, and $Y_{i:j}=\{y_i,\ldots,y_j\}$ for $1\leq i\leq j\leq m$. We partition the closed sets according to their membership of $a,d,f$. The following list is exhaustive; indices $j$ range from $0$ to $m$ and $1\leq i\leq j\leq m$ where an interval $Y_{i:j}$ occurs.

\medskip
\noindent\emph{Closed sets avoiding $d$:}
\begin{align*}
 &\varnothing,\quad Y_{i:j},\quad
    \{u\}\cup Y_j,\quad \{v\}\cup Y_j,\quad \{u,v\}\cup Y_j
       &&\text{(neither $a$ nor $f$)},\\
 &\{a\},\quad\{a,u\},\quad\{a,u,v\}
       &&\text{($a$, not $f$)},\\
 &\{f\},\quad \{f,v\}\cup Y_j,\quad \{f,u,v\}\cup Y
       &&\text{($f$, not $a$)}.
\end{align*}
\noindent\emph{Closed sets containing $d$:}
\begin{align*}
 &\{d\},\quad\{d\}\cup Y_{i:j},\quad
       \{d,u\}\cup Y_j,\quad\{d,u,v\}\cup Y_j
       &&\text{(neither $a$ nor $f$)},\\
 &\{a,d,u,v\}\cup Y_j &&\text{($a$, not $f$)},\\
 &E_r\setminus\{a\} &&\text{($f$, not $a$)},\\
 &E_r &&\text{(both $a$ and $f$)}.
\end{align*}

To see that the list is exhaustive, first note that $\varnothing$ is included. For each nonempty closed set $X$, let $I_k=P_k(X)$ be the least initial segment of the $k$th order containing $X$, so that $X=I_1\cap I_2\cap I_3$. If $a\in X$, the second prefix is full and the third contains every point except possibly $f$. When $f\notin X$, we have $X=I_1\setminus\{f\}$, which is a proper prefix of the first order. Its endpoint lies before $d$ or at $d,y_1,\ldots,y_m$, giving exactly the listed sets containing $a$ but not $f$. Similarly, if $f\in X$ and $a\notin X$, the first and third prefixes are full and $X$ is a proper prefix of the second order. This gives the listed $f$-sets. If both $a$ and $f$ belong to $X$, all three prefixes are full and $X=E_r$.

It remains to take $a,f\notin X$. For a nonempty $X$, the first and second prefixes are then proper. As both orders list the $y$-points in increasing index order, their intersection with $Y$ is an initial block $Y_j$, possibly empty. The third prefix meets $Y$ in a final block, since its $y$-points occur in reverse order. Consequently $X\cap Y$ is a consecutive interval $Y_{i:j}$, or an initial block $Y_j$ if the third prefix reaches $u$ and hence contains all of $Y$. If neither $u$ nor $v$ belongs to $X$, this gives $\varnothing$ or $Y_{i:j}$ when $d\notin X$, and $\{d\}$ or $\{d\}\cup Y_{i:j}$ when $d\in X$. If $u$ or $v$ belongs to $X$, the third prefix contains all of $Y$, so its $y$-part is $Y_j$. When $d\notin X$, any of the three nonempty patterns $\{u\}$, $\{v\}$ and $\{u,v\}$ can accompany $Y_j$. When $d\in X$, the occurrence of $v$ also forces $u$: the third order puts $u$ before $v$, and the first two prefixes already contain $u$ because they contain $d$. The only patterns are therefore $\{d,u\}\cup Y_j$ and $\{d,u,v\}\cup Y_j$.

Conversely, every set in the list is an intersection of the three prefixes. For instance, $Y_{i:j}$ is obtained by ending the prefixes at $y_j,y_j,y_i$, respectively, and $\{d\}\cup Y_{i:j}$ by ending them at $y_j,d,y_i$. The remaining $u,v,d$ patterns follow by ending the first prefix at $d$ when $j=0$ or at $y_j$ when $j\geq1$, and choosing the second and third endpoints among $v,y_j,u,d$ as appropriate. The sets containing exactly one of $a$ and $f$ are the proper prefixes already described. This proves the classification.

There are $m(m+1)/2$ nonempty $Y$-intervals. Counting the three lines of $d$-free sets gives
\begin{align*}
 \#\{X\in L_r:d\notin X\}
 &=\left(1+\frac{m(m+1)}2+3(m+1)\right)+3+(m+3)\\
 &=\frac{(m+4)(m+5)}2.
\end{align*}
The four lines of $d$-containing sets give
\begin{align*}
 \#\{X\in L_r:d\in X\}
 &=\left(1+\frac{m(m+1)}2+2(m+1)\right)
      +(m+1)+1+1\\
 &=\frac{(m+3)(m+4)}2.
\end{align*}
Adding and substituting $m=r-2$ yields $|L_r|=(r+2)^2$. By \eqref{eq:M}, $M_r$ consists of the latter $d$-containing sets together with the three distinct sets $\varnothing,\{a\},\{f\}$. Thus
\[
 |M_r|=\frac{(r+1)(r+2)}2+3,
 \qquad |C_r|=\frac{r(r+5)}2,
\]
completing the proof of Theorem~\ref{thm:main}.

\section{Consequences}

\begin{corollary}
There is no bound, as a function of convex dimension alone, on the number of minimal elements in the complement of a maximal proper sublattice of a finite atomistic convex geometry. This already occurs at convex dimension three.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:main} provides $r$ minimal complement elements for every $r\geq3$, while the convex dimension remains three.
\end{proof}

The threshold of three is sharp for this phenomenon: by \cite[Theorem~6.1]{Adaricheva2026}, at convex dimension two the complement always has a unique minimum. Since convex-geometry lattices are join-semidistributive, the two-maxima count is optimal whenever the complement has multiple minima. Indeed, a unique maximal element in a finite complement would be greatest, forcing the complement to be an interval with a unique minimum \cite[Theorem~4.5]{Adaricheva2026}. The complements here remain order-convex as subsets of $L_r$: if $X\subseteq Z\subseteq W$ with $X,W\in C_r$, then $d\notin Z$, and $Z$ contains a point of $\{u,v\}\cup Y$ because $X$ does. Consequently $Z\in C_r$.

These examples do not address the stronger semidistributive-lattice setting. Indeed, with $x=\{u\}$, $y=\{a\}$ and $z=\{v\}$, one has
\[
 x\wedge y=x\wedge z=\varnothing,
 \qquad x\wedge(y\vee z)=\{u\}.
\]
Thus $L_r$ fails meet-semidistributivity, although it is the lattice of a convex geometry.

\subsection*{Acknowledgement of AI assistance}
GPT-6 Pro assisted substantially with the mathematical development and examination of this construction, the literature investigation, and the drafting of the manuscript. The author takes responsibility for the presentation and mathematical claims.

\end{document}